\documentclass[aps,prl,10pt,floatfix,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{graphicx,booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={Stable Neutral Phase of a Single Left-Handed Spin(10) Multiplet: Unfiltered Stability, Flat-Twist Crossings, Hall Staircase, and Optical Absorption},
  pdfauthor={Jiaxu Wen}
}

\newtheorem{theorem}{Theorem}

\newtheorem{corollary}{Corollary}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\sgn}{sgn}

\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{Stable Neutral Phase of a Single Left-Handed Spin(10) Multiplet: Unfiltered Stability, Flat-Twist Crossings, Hall Staircase, and Optical Absorption}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{31 December 2026; version 1.5.0}

\begin{abstract}
We prove that a single left-handed $\mathrm{Spin}(10)$ $\mathbf{16}$ Weyl multiplet forms a stable phase at neutrality of three-dimensional static, finite-range lattice fermion Hamiltonians with fixed finite Fock cell, without imposing momentum-zero filters on perturbing vertices or common particle-number conservation. For any prescribed finite perturbation range, within a volume-independent ball of all cell-translation-invariant, parity-even, on-site $\mathrm{Spin}(10)$-invariant interactions, adjusting a single real density parameter restores neutrality while preserving the entire $1/L$-scale many-body spectrum, the canonical anticommutation algebra of the low-energy matter fields, absence of bulk symmetry breaking, and the leading thermal free energy $f(T)=e_\infty - \frac{14\pi^2}{45|\det V|(1-|V^{-T}w|^2)^2}T^4 + O(T^5)$ about a displaced tilted node $K$. Probing this general neutral phase with conserved on-site circle subgroups $T$ (charges $\pm 1$ with multiplicity $8$ each, $D=16$) and $T_5$ (charges $5,-3,1$ with multiplicities $1,5,10$, $D=80$)—including all orbital and interaction currents—establishes three sharp diagnostics even when a projected Green function has a zero away from $K$: (i) threading three flat $T_5$ boundary twists forces at least $151$ disjoint flux-space regions containing both an absolute ground-state degeneracy and a degeneracy in the $T_5=0$ sector (with at least $124$ isolated four-state clusters of charges $-5,0,0,5$ separated by a uniform $c/L$ gap); (ii) the bulk Hall slope obeys $2\pi\sigma^H_{ij}=n_k/R - DK_k/(2\pi)$ with an exact finite-size transverse Chern staircase away from cut neighborhoods $C_N(\phi)=Nn_z+D(1/2-\alpha_z)+\sum_q m_q q^2\lfloor \alpha_z-LK_z/(2\pi)-q\phi\rfloor$; and (iii) the integrated low-frequency real conductivity obeys $\lim_{\rho\downarrow 0}\rho^{-2}\int_{(0,\rho]}\operatorname{Re}\sigma_{aa}(dE)=D|Va|^2/(48\pi|\det V|)$, combining with the thermal coefficient into a velocity-independent bound $(1-|V^{-T}w|^2)^{-2}\ge 1$ that contrasts with $17/128$ for an equal-speed momentum-local benchmark.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Exact transverse Chern staircase and metric-free thermal-to-optical bound.} (a) Plateau values of the finite-size transverse Chern number $C_N(\phi)$ versus longitudinal twist $\phi=\theta_z/(2\pi)$ at zero background integer ($n_z=0$, $\alpha_z=1/2$) for the $T$ subgroup ($D=16$, $LK_z/2\pi=1/4$, solid blue: plateaus $0,-8,0$) and the $T_5$ subgroup with $C_N$ divided by five for display ($D=80$, $LK_z/2\pi=1/7$, dashed red). Vertical steps locate the ideal cuts; the plateau theorem applies away from their neighborhoods. (b) Velocity-independent ratio of the thermal $T^4$ coefficient to the determinant of the optical tensor, normalized to one untilted visible multiplet as in Eq.~\eqref{eq:ratio-bound}: for any single type-I chiral $\mathbf{16}$ cone it equals $(1-|V^{-T}w|^2)^{-2}\ge 1$ (blue curve), excluding the shaded region below $1$ occupied by the equal-speed-metric long-range comparison model of~\cite{MB,MN} (dashed red line at $17/128$).}
\label{fig:1}
\end{figure*}

\section{Introduction}

Establishing a microscopic finite-range lattice model of a single left-handed $\mathrm{Spin}(10)$ $\mathbf{16}$ spinor within a momentum-filtered interaction class~\cite{F} immediately raises two deeper questions: (1) Does that single chiral multiplet survive as a \emph{stable phase} when arbitrary short-range, symmetry-preserving perturbations \emph{without} momentum-zero leg filters are switched on? (2) Because a missing one-particle pole can still leave a conducting low-energy sector~\cite{GS1,GS2,MB,MN}, what Berry flux, Hall response, and positive optical absorption does an actual conserved internal current detect in this interacting phase when the node moves away from $k=0$ and a projected Green function develops a zero elsewhere?

Craig's Euclidean and Hamiltonian constructions~\cite{Craig26a,Craig26b} motivate asking which properties persist under local perturbations. Here one density adjustment suffices for the global-symmetry model (Table~\ref{tab:summary}). Dropping the fourth-order external-leg filter breaks the small-denominator bound used in~\cite{F}. We replace it with an exact multiscale shell renormalization group (RG) built on a trace-class finite-cell encoding with logarithmic harmonic shells, ordered time-slice Schatten bounds, and a running normal quadratic covariance. Because the center of $\mathrm{Spin}(10)$ forbids any singlet pairing bilinear, the zero-frequency inverse kernel has only four real parameters—three fixing the displaced Weyl node $K$ and one tuned by a single real density parameter to restore neutrality. Positivity of the ordinary partition function trace, combined with a time-only moment-inversion argument and separated-time correlation functions, identifies all $1/L$-scale ranks and field representations without assuming an invertible Green function on regular slices~\cite{WKA}.

We then couple the stable neutral phase to flat boundary twists and conserved currents of two on-site circle subgroups of $\mathrm{Spin}(10)$: $T$ (twice rotation in one vector plane; charges $\pm 1$, multiplicities $8,8$, $D=\sum m_q q^2=16$) and $T_5$ (sum over five oriented orthogonal planes; charges $5,-3,1$, multiplicities $1,5,10$, $D=80$). We prove a finite-volume lower bound of at least $151$ disjoint ground-state and neutral-sector level-crossing regions in three-dimensional $T_5$ twist space, derive the exact bulk Hall slope and finite-size transverse Chern staircase, and establish a strictly positive low-frequency absorption tensor whose determinant combines with the $T^4$ thermal free energy into a metric-free inequality $(1-|V^{-T}w|^2)^{-2}\ge 1$.

\begin{table*}[t]
\caption{\label{tab:summary}Summary of unfiltered phase stability, flat-twist degeneracies, Hall staircase, and optical-thermal diagnostics for the neutral single-$\mathbf{16}$ phase.}
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}p{104pt}p{104pt}p{208pt}l@{}}
\toprule
Diagnostic / Property & Setting & Exact Formula or Quantitative Bound & Result \\
\midrule
Unfiltered stability & Range-$r$ ball, 1 density tuning & Displaced tilted cone $w\cdot p-\sigma\cdot Vp$; all $1/L$ ranks match $\mathbf{16}$; no order & Thm.~\ref{thm:stability} \\
Thermal free energy & $T\downarrow 0$, fine lattice units & $f(T)=e_\infty-\frac{14\pi^2}{45|\det V|(1-|V^{-T}w|^2)^2}T^4+O(T^5)$; bare slope $\frac{14\pi^2}{45}$ & Thm.~\ref{thm:stability} \\
Coincidence cluster & Offset $\delta_L=2\pi\alpha-LK\to 0$ & Exactly $2^{32}$ states collapse to $0$ in $L(E-E_0)$, separated from rest & Thm.~\ref{thm:stability} \\
Flat $T_5$ twist crossings & 3D twists $\theta\in(\mathbb{R}/2\pi\mathbb{Z})^3$ & $\ge 151$ disjoint regions (absolute \& $T_5=0$ crossings); $\ge 124$ with $\{-5,0,0,5\}$ & Thm.~\ref{thm:crossings} \\
Hall slope & Cyclic $i,j,k$, neutral ball & $2\pi\sigma^H_{ij}=n_k/R - DK_k/(2\pi)$; reflection-compatible base has $n_k=0$ & Thm.~\ref{thm:hall} \\
Transverse Chern number & $\phi=\theta_z/(2\pi)$ away from cuts & $C_N=Nn_z+D(\frac{1}{2}-\alpha_z)+\sum_q m_q q^2\lfloor \alpha_z-LK_z/(2\pi)-q\phi\rfloor$ & Thm.~\ref{thm:hall} \\
Optical absorption & Conserved $T$ or $T_5$, bulk first & $a^tWa=\lim_{\rho\downarrow 0}\rho^{-2}\int_{(0,\rho]}\operatorname{Re}\sigma_{aa}(dE)=\frac{D|Va|^2}{48\pi|\det V|}$ & Thm.~\ref{thm:absorption} \\
Thermal-optical ratio & Eliminating speed metric $V$ & $c_{\mathrm{th}}/[16(7\pi^2/360)(48\pi/D)^3\det W]=(1-|V^{-T}w|^2)^{-2}\ge 1$ vs.\ $17/128$ & Cor.~\ref{cor:ratio} \\
\bottomrule
\end{tabular}
\end{table*}

\section{Unfiltered Phase Stability at Neutrality}

Start from the finite-cell, finite-range $\mathrm{Spin}(10)$-invariant base Hamiltonian of~\cite{F} on a three-dimensional lattice with cell side $R$ and cube side $L=NR$, equipped with logarithmic energy shells on the frame harmonics and a two-sided cosine switch so that the discarded auxiliary tail is trace-class while the physical complement remains inside the ordinary trace. Fix any finite perturbation range $r$, and add an arbitrary cell-translation-invariant, parity-even, self-adjoint, on-site $\mathrm{Spin}(10)$-invariant interaction $U$ of range at most $r$, together with a single real density counterterm $\mu$.

\subsection{Scale reduction and one-parameter neutral tuning}

Integrating out high-spin intervals, hard fermions, and ordinary spin fluctuations sequentially—bounding ordered joint traces on global time slices via Schatten norms \emph{before} taking absolute values of matrix entries to avoid short-interval rank losses (Appendix~A)—reduces the partition function to a small retarded effective fermion action plus a controlled extensive scalar log density.

We then integrate infrared momentum shells with the full running normal quadratic kernel retained in the covariance. In $3+1$ dimensions, all quartic and higher vertices contract in a weighted norm by the square of the scale ratio. Because the center of $\mathrm{Spin}(10)$ forbids a singlet pairing bilinear, the zero-frequency two-point inverse reduces to four real components: the linear part in $(K,\mu)$ is invertible. Moving the continuous remainder to the other side gives a self-map of a small ball; Brouwer yields a neutral setting (Supplement SP1, Sec.~7.3). No small divisor associated with $4K$ enters.

\begin{theorem}[Neutral phase stability, full spectrum, and thermodynamics]
\label{thm:stability}
For each finite range $r$ there exists a volume-independent radius $u_0(r)>0$ such that for every symmetric perturbation $U$ with $\|U\|_{\mathrm{loc}}<u_0(r)$, there exist a real density adjustment $\mu$ and a node $K$ with $|\mu|+|K|\le C_r\|U\|_{\rm loc}$ such that the adjusted system is neutral with an effective linear Hamiltonian $h(p)=w\cdot p\,1-\sigma\cdot Vp$ ($\det V>0$, $|V^{-T}w|<1$) around $K$:
\begin{enumerate}
  \setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item \emph{Thermodynamics:} In fine lattice units, the infinite-volume free energy per volume obeys
  \begin{equation}
    f(T) = e_\infty - \frac{14\pi^2}{45|\det V|(1-|V^{-T}w|^2)^2}\,T^4 + O(T^5).
    \label{eq:free-energy}
  \end{equation}
  \item \emph{All $1/L$ ranks:} For boundary signs $e^{2\pi i\alpha_j}$ and grid offset $\delta_L=2\pi\alpha-LK\bmod 2\pi$, along any converging offset subsequence every bounded window of $L(E-E_0)$ with endpoint off the free exterior-algebra sums of $\epsilon_\pm(p_n)=|Vp_n|\pm w\cdot p_n$ ($p_n=2\pi n+\delta_L$, $16$ colors each) eventually has the exact predicted rank and converging ordered energies. Whenever $\delta_L\to 0$, exactly $2^{32}$ states collapse to zero in scaled units, separated from the rest.
  \item \emph{Fields, compulsory zero, and no bulk order:} Properly normalized microscopic low-energy fields realize the CAR on the counted spaces with particle projector $(1-\sigma\cdot Vq/|Vq|)/2$ (Chern number $-1$), forcing a zero of the cell-local thermodynamic Green matrix away from $K$. Adding any bounded local even source profile yields a summable second-derivative scalar bound at zero source, ruling out local symmetry-breaking expectations and macroscopic order fluctuations.
\end{enumerate}
\end{theorem}

As a concrete bare-coupling test without momentum filters, perturbing the fine one-body matrix by $x_0[(1+\sin k_3)\sigma_3+\sin k_3\,1]$ together with the on-site four-creation invariant plus its adjoint at strength $v_0 x_0$ ($v_0\ne 0$ fixed) shifts the neutral node to $K=x_0 e_3+O(x_0^2)$ and gives an exact, $v_0$-independent first-order thermal slope:
\begin{equation}
  \left.\frac{d}{dx_0}\right|_{x_0=0}\lim_{T\downarrow 0}\frac{e_\infty(x_0)-f(T,x_0)}{T^4} = \frac{14\pi^2}{45}.
  \label{eq:bare-slope}
\end{equation}

\section{Flat-Twist Ground-State Crossings}

Fix any neutral Hamiltonian from Theorem~\ref{thm:stability} and thread three flat boundary twist angles $\theta\in(\mathbb{R}/2\pi\mathbb{Z})^3$ coupled to the conserved on-site circle subgroup $T_5$ (charges $q\in\{5,-3,1\}$ with multiplicities $m_q\in\{1,5,10\}$, satisfying $\sum m_q q = \sum m_q q^3 = 0$ and $D=\sum m_q q^2=80$).

Each charge family $q$ produces $|q|^3$ resonant centers in twist space solving $q\theta = 2\pi\alpha - LK\pmod{2\pi}$: specifically $125$ centers for $q=5$, $27$ for $q=-3$, and $1$ for $q=1$. Compressing the normalized low-energy fields onto the entire gapped low cluster over a small ball $B$ around any limiting center (Appendix~A) constructs a smooth, charge-preserving Fock frame on $B$. On $\partial B$, the simple ground line deforms without closing the gap to the determinant of the occupied negative spin lines, assigning each isolated center the outward Berry flux (in units of $2\pi$, convention $-i\langle u|du\rangle$)
\begin{equation}
  C_B = -\sum_{q\in I_B} m_q\sgn q,
  \label{eq:flux-formula}
\end{equation}
giving $-1$, $+5$, and $-10$ for isolated $q=5,-3,1$ centers, respectively (Table~\ref{tab:t5-flux}).

\begin{table}[ht]
\caption{\label{tab:t5-flux}Flat-$T_5$ twist centers, isolated Berry fluxes (in units of $2\pi$), and longitudinal slice jumps for one left-handed $\mathbf{16}$.}
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
Charge $q$ & Mult.\ $m_q$ & Centers $|q|^3$ & Isolated flux & Slice jump \\
\midrule
$5$ & $1$ & $125$ & $-1$ & $-25$ \\
$-3$ & $5$ & $27$ & $+5$ & $+45$ \\
$1$ & $10$ & $1$ & $-10$ & $-10$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Flat-twist degeneracy lower bound]
\label{thm:crossings}
In every sufficiently large cube $L=NR$ at fixed neutral coupling, there exist at least $151$ disjoint regions in $(\mathbb{R}/2\pi\mathbb{Z})^3$, each containing both a degeneracy of the absolute ground state and a degeneracy of the lowest level in the $T_5=0$ sector (possibly at different twists). In at least $124$ of these regions, the lowest four eigenstates have charges $\{-5,0,0,5\}$ separated from all higher levels by at least $c/L$ ($c>0$ independent of $L$), and the two neutral states must cross.
\end{theorem}

The count $151$ is topological and robust to arbitrary center approaches: coprimality of $5$ and $3$ allows at most one collision between fifth- and third-grid centers (merged index $+4\ne 0$), while any collision with the unit grid forces a triple merger (merged index $-6\ne 0$), leaving at least $153-2=151$ nonzero-flux balls and at least $125-1=124$ isolated $q=5$ balls. Since $e^{i\pi T_5}$ implements fermion parity on the full Fock space, suitable boundary signs yield a simple singlet ground state of charge $0$ throughout the connected exterior, so every nonzero boundary Chern number obstructs a simple ground line inside the ball both absolutely and in $T_5=0$.

\section{Hall Response and Exact Finite-Size Chern Staircase}

For either conserved subgroup $T$ ($D=16$) or $T_5$ ($D=80$), we evaluate the antisymmetric Euclidean current-current slope $\sigma^H_{ij}$ directly from the microscopic Ward identity and two-current RG expansion, retaining open nonanalytic bubble chains across all scales without invoking a nonsingular Green-function interpolation~\cite{WKA}.

\begin{theorem}[Bulk Hall law and transverse Chern staircase]
\label{thm:hall}
For cyclic $(i,j,k)$, throughout the neutral stability ball the bulk Hall slope satisfies
\begin{equation}
  2\pi\sigma^H_{ij} = \frac{n_k}{R} - \frac{D K_k}{2\pi},
  \label{eq:hall-law}
\end{equation}
where $n_k\in\mathbb{Z}$ is constant across the ball ($n_k=0$ on a reflection-compatible time-reversal-invariant base, even under time-reversal-breaking perturbations). Away from cut neighborhoods in the longitudinal twist $\phi=\theta_z/(2\pi)$, the exact finite-size transverse many-body Chern number is
\begin{equation}
  \begin{aligned} C_N(\phi)&=Nn_z+D(1/2-\alpha_z)\\&\quad+\sum_q m_q q^2\left\lfloor\alpha_z-\frac{LK_z}{2\pi}-q\phi\right\rfloor.\end{aligned}
  \label{eq:chern-staircase}
\end{equation}
\end{theorem}

Unfolding the two transverse momentum sums by twist averaging~\cite{Wa} isolates the finite-minus-bulk Hall defect as the mesh quadrature of the occupied-band Berry curvature plus $O_\delta(L^{-2})$ whenever shifted grids stay separated from $K$ by at least $2\pi\delta/L$. Cubic charge cancellation ($\sum m_q q^3=0$) removes continuous $\phi$-dependence between jumps, while the quadratic sum $D=\sum m_q q^2$ tracks node displacement. Comparing consecutive system sizes fixes $n_z$ by integrality. For the bare perturbation~\eqref{eq:bare-slope} on the $n_z=0$ base with $\alpha=(0,0,1/2)$ and $x_0=\pi/(2L)$, Eq.~\eqref{eq:chern-staircase} gives exact $T$-Chern plateaus $0, -8, 0$ with limiting cuts at $\phi=1/4, 3/4$ as $L\to\infty$ (Fig.~\ref{fig:1}(a)); at $x_0=2\pi/(7L)$ all $153$ regions of $T_5$ separate cleanly.

\section{Optical Absorption and Metric-Free Ratio Bound}

Finally, we compute the low-frequency real conductivity measure $\operatorname{Re}\sigma_{aa}(dE)$ along any real unit direction $a\in\mathbb{R}^3$ for the conserved current $T$ or $T_5$ in the thermodynamic limit first.

\begin{theorem}[Conserved-current optical absorption]
\label{thm:absorption}
In the bulk limit taken first, the Drude weight vanishes and the integrated low-frequency real conductivity obeys
\begin{equation}
  a^t W a = \lim_{\rho\downarrow 0}\rho^{-2}\int_{(0,\rho]}\operatorname{Re}\sigma_{aa}(dE)
  = \frac{D|Va|^2}{48\pi|\det V|},
  \label{eq:opt-tensor}
\end{equation}
with the same integrated limit along $|Q|=o(\rho)$. In the convention of Supplement SP2, Eqs.~(29)--(32), the coefficient of $\Omega^2\log(1/|\Omega|)$ in $\Pi_{aa}(0)-\Pi_{aa}(\Omega)$ is $4a^t W a/\pi$.
\end{theorem}

Combining $\det W = (D/(48\pi))^3 |\det V|^{-1}$ with the thermal coefficient $c_{\mathrm{th}}=\lim_{T\downarrow 0}(e_\infty-f(T))/T^4$ from~\eqref{eq:free-energy} eliminates the unknown renormalized velocity matrix $V$ completely:

\begin{corollary}[Metric-free thermal-to-optical inequality]
\label{cor:ratio}
Throughout the neutral stability ball,
\begin{equation}
  \frac{c_{\mathrm{th}}}{16\,(7\pi^2/360)\,(48\pi/D)^3\,\det W}
  = \frac{1}{(1 - |V^{-T}w|^2)^2} \ge 1.
  \label{eq:ratio-bound}
\end{equation}
\end{corollary}

Corollary~\ref{cor:ratio} sharply distinguishes our finite-range single-$\mathbf{16}$ phase from long-range momentum-local constructions~\cite{MB,MN}, where gapping one pole leaves a neutral vertical transition at energy $2|h|$ that adds only $1/16$ to the thermal weight of one visible cone while doubling the strictly uniform optical coefficient—yielding a normalized ratio of $17/128 < 1$ in the equal-speed-metric benchmark (Fig.~\ref{fig:1}(b)), below the single-cone bound. Here each benchmark uses its own visible sector: 16 colors and charge sum $D$ in Eq.~\eqref{eq:ratio-bound}, one unit-charge visible cone in Supplement SP2, Eq.~(35).

\section{Discussion}

The node can move under unfiltered perturbations while twist crossings and optical absorption persist. The Hall slope measures the displacement modulo a fixed integer background; the thermal-to-optical ratio removes the speed metric. Extending these diagnostics to dynamical gauge fields, finite magnetic flux densities and pointwise optical line shapes remains open.

\paragraph{Proof guide.} Supplement SP1, Secs.~2--5, constructs the finite-cell model from the filtered starting point of Ref.~\cite{F}. Sections 6--12 control the neutral trajectory, trace and low-energy fields. Supplement SP2, Secs.~4 and 9, gives the crossing argument; Secs.~5--8 and 10--12 derive the Hall staircase and optical response. Appendix A summarizes the trace inversion and ground-line construction.

\section*{Acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing both the supercomputing system used for numerical calculations and high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820367/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820367}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

{\interlinepenalty=10000
The main results of this work were obtained on December 14, 2026, and a summary of these results was publicly released on the same day. \href{https://jiaxu-wen.github.io/Torchbearer/work/TB-W230/}{TB-W230} was \href{https://github.com/jiaxu-wen/Torchbearer/commit/5483beed82d82b2eaeb94924bb19439a3f3e6627}{committed at 19:43:21 UTC} and \href{https://github.com/jiaxu-wen/Torchbearer/actions/runs/49376014073}{published on GitHub Pages at 19:44:03 UTC}. The \href{https://doi.org/10.5281/zenodo.25566510}{first preprint} appeared on December 23, 2026.\par}

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.

\appendix
\renewcommand{\theequation}{A\arabic{equation}}
\setcounter{equation}{0}

\section{Fixed-Cell Reconstruction, Time-Only Trace Inversion, and Fock-Frame Crossing Proof}

\emph{Closing the fixed-cell scales and time-only trace inversion.} To pass from the truncated finite-cell Hamiltonian to the ordinary partition function $Z(\beta)=\Tr e^{-\beta H}$ without multiplying a fixed truncation error $\delta$ by the spacetime volume $\beta L^3$, we compare against a removable Gaussian sector on the low embedding support (where $B_0^\circ = J_p^* T(1+C_H T)^{-1} J_p$ and $W_0^\circ=0$). Resolving high- and low-spin intervals on separate assigned copies, each global time slice of length $v$ satisfies $\|Qe^{-vD}\|_{\beta/v}\le e^{-gv/2}(\Tr_Q e^{-\beta D/2})^{v/\beta}$; tensoring slots within each slice preserves joint event norms without rank loss. Choosing sequentially $\delta < q_*/5$, $\Lambda > \max(1+B_{\mathrm{loc}}, 2Ca, 5a^2/q_*)$, $J_*\eta_s < q_*/5$, and $C_D u < q_*/5$ yields $d_0^{-1}\|B_0-B_0^\circ\|_{d_0}+g_0\le C_0 q$ with $C_0$ fixed before truncation. Comparing $\log Z(ktL)-k\log Z(tL)$ in the same cube for integer $k\ge 2$ cancels all terms linear in $\beta$ at every spatial momentum; eight-fold integration by parts in nonzero time images bounds the residual Matsubara defect by $O_{t,k}(L^{-1})$, yielding
\begin{equation}
  \log\frac{Z(ktL)}{Z(tL)^k} = \log\frac{F_{\delta_L}(kt)}{F_{\delta_L}(t)^k} + O_{t,k}(L^{-1}).
  \label{eq:app-time-ratio}
\end{equation}
Exponentiating~\eqref{eq:app-time-ratio} fixes all positive integer moments of the Gibbs probability measure $\sum_j p_j\delta_{p_j}$ on $[0,1]$, determining its weak limit and recovering every bounded scaled excitation energy and exact integer multiplicity—including the $2^{32}$ coincidence cluster—directly from the ordinary trace.

\emph{Simplified Fock-frame proof of Theorem~\ref{thm:crossings}.} Along any convergent offset subsequence, let $D_L=L(H_{\mathrm{mic}}(\theta)-E_0(\theta))$. Two- and four-point separated-time limits at scaled Matsubara frequencies show that the normalized low-energy fields $b_L=Z^{1/2}c_k$ have subsequential limits $b$ satisfying the joint CAR and $[D,b]=-h(p)b$ on the full limiting spectrum. On a small ball $B$ around a limiting twist center with incident families $I_B$ ($r=2\sum_{I_B} m_q$), the spectral projection $P$ of $D_L$ below $3g/4$ is smooth of rank $2^r$ and uniformly gapped from higher levels. The compressed operators $a=Pb_LP$ obey CAR and $[D_L|_P,a]=-h(p_{q,L})a$ up to $o(1)$ uniformly on $B$. Applying all ordered creation monomials to a smooth unit section of the simple lowest occupation line of $\sum_i a_i^\dagger a_i$ and orthonormalizing via $U=W(W^\dagger W)^{-1/2}$ produces a smooth, charge-preserving frame satisfying
\begin{equation}
  U^\dagger D_L U = d\Gamma\!\left(\bigoplus h(p_{q,L})\right) + \lambda_L(\theta)\,1 + o(1).
  \label{eq:app-fock-frame}
\end{equation}
On $\partial B$, straight interpolation after subtracting the scalar preserves the ground gap and maps the ground line to the determinant of the occupied negative spin projectors $(1+\sigma\cdot\widehat{Vp})/2$, each contributing degree $-\sgn q$ through $p_{q,L}=-q(\theta-\theta_{q,L})$ and yielding~\eqref{eq:flux-formula} without requiring Hall or optical inputs.


\begin{thebibliography}{99}

\bibitem{F} J.~Wen, \textit{One Left-Handed $\mathrm{Spin}(10)$ Spinor from Local Quantum Matter: Microscopic Spectrum, Optical Absorption, and Chiral Winding Transfer}, version 1.1.0, \href{https://doi.org/10.5281/zenodo.25660423}{Zenodo 25660423} (2026), Supplement, SP1.

\bibitem{Craig26a} N.~Craig, \textit{A gauge-invariant measure for lattice chiral fermions}, [arXiv:2610.09093v1] (2026).

\bibitem{Craig26b} N.~Craig, \textit{Hamiltonian formulation of chiral lattice gauge theories}, [arXiv:2612.33953v1] (2026).

\bibitem{GMP} A.~Giuliani, V.~Mastropietro, and M.~Porta, \textit{Anomaly non-renormalization in interacting Weyl semimetals}, Commun.\ Math.\ Phys.\ \textbf{384}, 997--1060 (2021), [arXiv:1907.00682v3].

\bibitem{WKA} W.~Witczak-Krempa, M.~Knap, and D.~Abanin, \textit{Interacting Weyl semimetals: characterization via the topological Hamiltonian and its breakdown}, Phys.\ Rev.\ Lett.\ \textbf{113}, 136402 (2014), [arXiv:1406.0843v2].

\bibitem{GWB} L.~Gioia, C.~Wang, and A.~A.~Burkov, \textit{Unquantized anomalies in topological semimetals}, Phys.\ Rev.\ Research \textbf{3}, 043067 (2021), [arXiv:2103.09841v2].

\bibitem{Wa} H.~Watanabe, \textit{Insensitivity of bulk properties to the twisted boundary condition}, Phys.\ Rev.\ B \textbf{98}, 155137 (2018), [arXiv:1803.06558v3].

\bibitem{KN} S.~Kourtis, T.~Neupert, C.~Mudry, M.~Sigrist, and W.~Chen, \textit{Weyl-type topological phase transitions in fractional quantum Hall like systems}, Phys.\ Rev.\ B \textbf{96}, 205117 (2017), [arXiv:1708.04244v2].

\bibitem{GS0} M.~Golterman and Y.~Shamir, \textit{Propagator zeros and lattice chiral gauge theories}, Phys.\ Rev.\ D \textbf{109}, 034505 (2024), [arXiv:2311.12790v2].

\bibitem{Z} M.~Zeng, F.~Xu, D.-C.~Lu, and Y.-Z.~You, \textit{Optical conductivity in symmetric mass generation insulators}, [arXiv:2405.05339v1] (2024).

\bibitem{GS1} M.~Golterman and Y.~Shamir, \textit{Constraints on the symmetric mass generation paradigm for lattice chiral gauge theories}, [arXiv:2505.20436v3] (2025).

\bibitem{GS2} M.~Golterman and Y.~Shamir, \textit{Symmetric mass generation and the Nielsen--Ninomiya theorem}, [arXiv:2603.15985v1] (2026).

\bibitem{MB} T.~Meng and J.~C.~Budich, \textit{Unpaired Weyl nodes from long-ranged interactions: fate of quantum anomalies}, Phys.\ Rev.\ Lett.\ \textbf{122}, 046402 (2019), [arXiv:1804.05078v3].

\bibitem{MN} T.~Morimoto and N.~Nagaosa, \textit{Weyl Mott insulator}, Sci.\ Rep.\ \textbf{6}, 19853 (2016), [arXiv:1508.03203v2].

\bibitem{TorchbearerWen2026} J.~Wen, M.~Liu, and C.-K.~Duan, \emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo, v1.1.0, \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333} (2026).
\end{thebibliography}
\end{document}